\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Five-rank interpolation and the Ingleton inequality}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Five-Rank Interpolation and the Ingleton Inequality},
  pdfkeywords={matroids, weak maps, rank interpolation, Ingleton inequality}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\usepackage{upquote}
\DeclareMathOperator{\Span}{span}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Five-Rank Interpolation and the Ingleton Inequality}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Given a finite matroid, can a matrix over a fixed infinite field preserve every independent set, the total rank and five prescribed subset ranks? A necessary condition for success on every list of five subsets is Ingleton's inequality. We reduce universal sufficiency to a finite list of problems on twenty subspaces. The list is independent of the field. Over algebraically closed fields this gives a decision procedure, and the answer can differ from the characteristic-zero answer at only finitely many primes. We also prove two positive results. On any Ingleton matroid, interpolation is possible whenever at least three of the five tests have hyperplane rank. For arbitrary tests, Ingleton is sufficient if the rank or corank is at most five, or if there are at most fifteen elements. The second result uses exhaustive enumeration of incidence data and integer certificates valid in every characteristic. The unrestricted converse remains open.
\end{abstract}


\section{Five prescribed ranks}
Throughout, $K$ is an infinite field and all ground sets are finite. A rank-$r$ matroid $M$ on $E$ prescribes which $r$-subsets have to be bases. A generic $r$-row matrix over an infinite field preserves all of them. The difficulty begins when some dependent sets must keep their exact ranks. Write $\rho$ for the rank of $M$ and $n=|E|$. A \emph{dominator} over $K$ is an $E$-indexed matrix of columns in $K^r$ whose rank function $h$ satisfies
\[
                 h(X)\ge \rho(X)\qquad(X\subseteq E).
\]
Equivalently every basis survives, so the identity is a rank-preserving weak map from the column matroid to $M$. A \emph{test} is a subset $A$ on which we require $h(A)=\rho(A)$. We write $\mathsf{I}_5(K)$ for the matroids admitting a dominator exact on each prescribed list of at most five tests. The same matrix must pass all tests on the list. A different list may use a different matrix. Requiring a single matrix for all lists would amount to representability over $K$.

Four tests always admit such a matrix over an infinite field \cite[Theorem~1.1]{four}. At five tests the classical Ingleton inequality \cite{ing} enters. With juxtaposition denoting union, write
\begin{equation}\label{ing}
\begin{aligned}
 I_\rho(A,B;C,D)={}&\rho(AB)+\rho(AC)+\rho(AD)+\rho(BC)+\rho(BD)\\
                   &-\rho(A)-\rho(B)-\rho(CD)-\rho(ABC)-\rho(ABD).
\end{aligned}
\end{equation}
A rank function is \emph{Ingleton} if this is nonnegative for every quadruple, allowing arbitrary overlaps. For the five positive sets in \eqref{ing}, an exact dominator gives $I_\rho\ge I_h\ge0$ because only ranks with negative signs can increase. For instance, on four disjoint pairs $A,B,C,D$ the rank-four V\'amos matroid has the five positive unions as its only nonbases of size four. The sum is $15-16=-1$. Its five prescribed ranks already rule out a dominator. The question here is whether a different obstruction can occur when every such sum is nonnegative.

\Needspace{11\baselineskip}
\begin{theorem}[Finite reduction]\label{main}
Put $B=6191\cdot 2^{10}\cdot 10^{3095}$. For a fixed infinite field $K$, the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Every Ingleton matroid belongs to $\mathsf I_5(K)$.
\item Every member of the finite list of twenty-subspace problems in Theorem~\ref{thm:finite41} has a solution over $K$.
\item Every Ingleton matroid of rank at most $B$ on at most $10B-29$ elements belongs to $\mathsf I_5(K)$.
\end{enumerate}
The list is independent of $K$. The assertion is decidable for algebraically closed fields, both in a specified characteristic and simultaneously in all characteristics.
\end{theorem}

\begin{theorem}[Positive cases]\label{positive}
Let $K$ be infinite and $M$ Ingleton.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Any list of five tests with at least three of rank $r-1$ admits an exact dominator. The same holds if at least three complementary tests have hyperplane rank in the dual.
\item If $\min(r,n-r)\le5$ or $n\le15$, then $M\in\mathsf I_5(K)$.
\end{enumerate}
\end{theorem}

Theorem~\ref{main} and part (a) of Theorem~\ref{positive} have direct proofs. Part (b) is computer-assisted. For instance, on an Ingleton matroid with $n=16$ and $r=8$, three tests of rank seven permit any two additional tests. The result for arbitrary lists stops at fifteen elements unless the rank or corank condition applies. The large constant $B$ is a finiteness bound only.

\paragraph{Related work and the meaning of five.}
The four-test theorem and the V\'amos obstruction locate the first possible failure \cite{four}. The positive-support problem for information inequalities \cite{five} counts the coordinates where a linear functional has positive coefficients. Here each list requires a matrix at the original integer ranks, without scaling. Moreover five tests can involve many more than five underlying variables. The five-variable linear rank inequalities of Dougherty, Freiling and Zeger \cite{dfz} address a different parameter. We compare the two counts after Proposition~\ref{prop:positive41}.

The reduction uses the disjoint form of Ingleton \cite{gcg42} and the natural matroid of an integer polymatroid \cite{natural36}. We give a direct preservation proof for the passage between them. We also adapt the tight and modular decomposition of polymatroids \cite{tight} to a lattice of upper sets. Results on the abundance of Ingleton matroids \cite{nelson} concern the input class. Here we seek an exact witness on five sets subject to domination on \emph{all} subsets.

\paragraph{Proof plan.}
We reduce minimal failures to twenty membership classes in Section~\ref{basic}. Section~\ref{cone} constructs the fixed finite list. The three-hyperplane proof in Section~\ref{sec:threehyp84} supplies the remaining size estimate in Section~\ref{counts}. Sections~\ref{normal} and~\ref{check} turn the incidence data into certificates for part (b).

\section{Reductions for a failing list}\label{basic}
An integral polymatroid is a normalized, nondecreasing, submodular integer set function. We also use real polymatroids. An ordinary matroid rank is an integral polymatroid with singleton ranks at most one. Write $\mu(X,Y)=\rho(X)+\rho(Y)-\rho(XY)$, a quantity nondecreasing in each argument. We frequently use \eqref{ing} in the form
\begin{equation}\label{mutual}
 \rho(CD)\le -\mu(A,B)+\mu(AC,BC)+\mu(AD,BD).
\end{equation}
For subspaces put $L=U_A\cap U_B$, where $U_A$ denotes the span on $A$. The last two terms are at least $\dim(U_C+L)$ and $\dim(U_D+L)$, respectively. Their sum is at least $\dim(U_C+U_D)+\dim L$, proving necessity for linear ranks and hence for $\mathsf I_5(K)$.

\subsection{Disjoint arguments, duality and cyclic flats}
We recall the disjoint reduction of \cite[Theorem~2]{gcg42}. Move each point occurring in at least two arguments into all four. The signed sum cannot increase. Indeed let $\Delta(X)$ be the marginal of that point with it removed from the sets on the right. For its three possible pairs of positions up to symmetry the changes are
\[
\begin{array}{c|ccc}
\text{positions}& A,B&C,D&A,C\\\hline
\text{change}&-\Delta(CD)&\Delta(AB)-\Delta(A)-\Delta(B)&\Delta(BD)-\Delta(B).
\end{array}
\]
With three occurrences only negative terms can change. Thus one need only test four disjoint exclusive parts over a common part $L$, equivalently the exclusive parts for the conditioned function $\rho(LX)-\rho(L)$. An empty exclusive part leaves submodularity or monotonicity. For instance, with the first part empty the sum is $\mu(C,D)$ after conditioning, and with the third empty it is $\rho(AD)+\rho(BD)-\rho(D)-\rho(ABD)$.

Deletion and conditioning preserve Ingleton. For duality use
\[
             \rho^*(X)=|X|-r+\rho(E\setminus X).
\]
In the disjoint form the cardinalities cancel. Taking complements interchanges the roles of the pairs $(A,B)$ and $(C,D)$ and exchanges the common and unused parts. Hence the dual is Ingleton. For a matrix the orthogonal complement of its row space represents the dual. The same formula transfers domination and exactness on complementary tests in either direction.

One can close a test and then remove all coloops of the restriction to its closure. The remaining set $F$ is a cyclic flat, meaning a flat with no coloops in its restriction. Indeed removing these coloops leaves a flat, and each removed element belongs to the original test $X$ since $X$ spans its closure. Thus
\begin{equation}\label{cycformula}
                      \rho(X)=\rho(F)+|X\setminus F|.
\end{equation}
Exactness on $F$ forces exactness on $X$ by the same upper bound. Cyclic flats are complemented by cyclic flats in the dual, directly by the dual rank formula. Independent and spanning tests are automatic. We call the other tests active.

\subsection{Lifting a contraction}
Call an exact dominator for a given list a \emph{witness}. The infinite-field hypothesis is used even in the first lift below. Over $\mathbb F_2$, for example, the contraction of the uniform matroid $U_{2,4}$ by one point admits a rank-one witness. The original would require four distinct directions in a plane with only three, even for the single test consisting of the contracted point.

A generic choice below means avoiding the zeros of a finite product of nonzero polynomials in independent parameters. Over an infinite field this can always be done.
\begin{lemma}\label{one}
Let a nonloop $e$ belong to all but at most one test, with the avoiding test, if present, not spanning $e$. A dominator for $M/e$ exact on the tests with $e$ removed yields one for the original list.
\end{lemma}
\begin{proof}
Use $(0,1)$ for $e$ and lift all projected columns $v_x$ to $(v_x,z_x)$. Set $z_x=0$ on the avoiding test. This gives the test ranks by projection. A basis containing $e$ survives. For a basis avoiding it the projections have rank $r-1$ by domination, hence a unique relation up to scale. The part of the basis in the avoiding test stays independent in $M/e$, so a free coordinate breaks this relation. Choose simultaneously for all bases.
\end{proof}

\begin{lemma}[A small common part]\label{lem:lift41}
Assume $M$ is loopless. Let $e$ be a point lying in three of five prescribed sets. Suppose the two avoiding sets $D,F$ do not span $e$ individually, and $|D\cap F|\le1$. Every witness for the five induced tests in $M/e$ lifts to a witness for the original family.
\end{lemma}
\begin{proof}
Write $v_x$ for the columns in the contraction. Use $(0,1)$ for $e$ and $(v_x,z_x)$ elsewhere. Impose $z_x=0$ on $D$, and $z_x=\lambda(v_x)$ on $F$, with $\lambda$ an arbitrary linear functional annihilating $[D\cap F]$, the span of the projected common columns. Use free coordinates elsewhere. This preserves the two avoiding ranks by the graph construction and preserves the three containing ranks by projection.

A target basis containing $e$ is automatically preserved. On a basis $B$ avoiding $e$ the projections have a unique relation up to scale. If it uses a point outside $D\cup F$ then the last row can break it. Otherwise split its support between $B\cap D$ and $B\cap(F\setminus D)$. Both parts are independent in the contraction, so their weighted sums are $w,-w$ with $w\ne0$. Only $w\in[D\cap F]$ could prevent a choice of $\lambda$ breaking the relation. This would require a common point $p$ with nonzero column spanned by both parts. Their cardinalities equal their projected ranks, so domination implies that both parts span $p$ in $M/e$. Since $e$ is outside the closure of each avoiding set, both also span $p$ in $M$. The common point $p$ is a nonloop of $M$. If the two disjoint parts are $X,Y$, submodularity on $Xp,Yp$ gives
\[
 \rho(XY)+1\le \rho(Xp)+\rho(Yp)=|X|+|Y|,
\]
contrary to independence in $M$. Thus each required determinant is a nonzero polynomial on the parameter space and a simultaneous choice exists.
\end{proof}

\begin{lemma}[Incidence reduction]\label{inc}
Suppose an Ingleton matroid fails to belong to $\mathsf I_5(K)$ but all its proper minors belong. It is simple and cosimple. For any failing list reduced to cyclic flats, all five flats are distinct and active, and every point belongs to two or three of them. The same holds in the dual for the complementary list.
\end{lemma}
\begin{proof}
Deleting loops and retaining one representative per parallel class suffices. Replace tests by their images on the representatives. Use zero columns on loops and copies on parallel elements when restoring the target. Thus the matroid is simple, and duality gives cosimplicity. By \eqref{cycformula} and four-set interpolation \cite{four} all five cyclic flats must be distinct and active. A point in at least four contradicts Lemma~\ref{one} by contracting it. A point in at most one gives the dual contradiction. Every proper minor of the dual has interpolation by dualizing the corresponding minor of the original.
\end{proof}

Index the tests $E_i$ by $i\in I=\{0,1,2,3,4\}$. Write $X_{ij}$ for the elements with membership set $\{i,j\}$, and $Y_{ij}$ for those with membership set $I\setminus\{i,j\}$. Let $x_{ij},y_{ij}$ be their sizes. For $F_{ij}=E_i\cap E_j$ put
\[
 f_{ij}=|F_{ij}|,\qquad m_{ij}=|E\setminus(E_i\cup E_j)|.
\]
Then Lemma~\ref{lem:lift41} and its dual give
\begin{equation}\label{eq:small41}
 y_{ij}>0\ \Longrightarrow\ f_{ij}\ge2,\qquad
 x_{ij}>0\ \Longrightarrow\ m_{ij}\ge2.
\end{equation}

\paragraph{Ranks of intersections.} Every $X_{ij}$ consists of coloops of the restriction to $F_{ij}$. Otherwise delete a member in a circuit there, interpolate on the deletion and restore it by a generic linear combination of the remaining columns of $F_{ij}$. The two test ranks do not increase and each required target basis determinant is nonzero for some such combination, since some remaining point there replaces the deleted element in that basis. Otherwise the rest of the basis would span the deleted point. The same argument on a triple intersection shows that every $Y_{ij}$ is independent, because the whole triple intersection is that class. These conclusions apply in both orientations. In particular, writing
\[
 l_{ij}=x_{ij}+\min(2,f_{ij}-x_{ij}),\qquad
 l^*_{ij}=y_{ij}+\min(2,m_{ij}-y_{ij}),
\]
we have $\rho(F_{ij})\ge l_{ij}$ by simplicity. The dual bound gives $\rho(E_i\cup E_j)\ge r-m_{ij}+l^*_{ij}$. With $a_i=\rho(E_i)$ we obtain
\begin{align}
 l_{ij}\le\rho(F_{ij})\le u_{ij}=\min\{&
 a_i-\mathbf1_{F_{ij}\ne E_i},\ a_j-\mathbf1_{F_{ij}\ne E_j},\nonumber\\
 &a_i+a_j-r+m_{ij}-l^*_{ij}\}.\label{eq:pair41}
\end{align}
If $x_{ij}>0$, $F_{ij}$ cannot be the whole of either cyclic flat, because of its coloops. Applying this in the dual also excludes nesting when $y_{ij}>0$. Finally for $h\ne i,j$ put $Z=F_{ij}\cap E_h$. Since $Z$ is an independent flat,
\begin{equation}\label{eq:triple41}
 |Z|+\mathbf1_{Z\ne F_{ij}}\le u_{ij},\qquad
 |Z|+\mathbf1_{Z\ne E_h}\le a_h .
\end{equation}
All the incidence bounds just obtained hold in arbitrary rank.

\section{A finite list independent of the field}\label{cone}
The twenty classes in Lemma~\ref{inc} have a useful order. An element may borrow the available space of any type containing all its test labels. This permits rank data on upper sets alone. To reverse the reduction we need to turn integer rank data back into an ordinary Ingleton matroid.

\subsection{Preservation under expansion}
\begin{lemma}[Splitting off one point]\label{lem:split41}
Let $h$ be an integral polymatroid satisfying Ingleton, and let $i$ be an index. Add a new index $e$ by leaving the old values unchanged and putting
\begin{equation}\label{eq:split41}
 h'(Se)=\min\{h(S)+1,h(S\cup\{i\})\}.
\end{equation}
Then $h'$ is an integral polymatroid satisfying Ingleton.
\end{lemma}
\begin{proof}
Monotonicity is immediate. The marginal of $e$ on $S$ is the minimum of one and the marginal of $i$, hence is nonincreasing. This proves the mixed submodularity inequalities. For two arguments containing $e$, choose the minimizing alternatives in \eqref{eq:split41}. Apply submodularity to the two old sets with $i$ adjoined where chosen. If just one choice adjoins $i$, use the alternative adjoining $i$ on the union and the alternative adding one on the intersection, using monotonicity for the old intersection. The equal-choice cases use that same choice on both sides.

For Ingleton, use the disjoint reduction on $h^\prime$, now known to be submodular. Thus $T$ below is empty, a singleton, or $[4]$. Write the four old arguments as $A_1,\ldots,A_4$ after removing $e$, and let $T\subseteq[4]$ record where $e$ occurred. For $S\subseteq[4]$ put $A_S=\bigcup_{j\in S}A_j$ and $t_S=h(A_S\cup\{i\})-h(A_S)$. The ten labels in the signed sum are
\[
 \mathcal P=\{12,13,14,23,24\},\qquad
 \mathcal N=\{1,2,34,123,124\}.
\]
Let $F$ be the labels with $t_S>0$. This is a down-set in the inclusion order on these ten labels. Write $P_R,N_R$ for the labels of $F$ on the respective sides meeting $R$. By integrality, inserting $e$ lowers the old signed sum by exactly $d=|N_T|-|P_T|$.

If $d>0$ we claim that some $R\subseteq[4]$ has $|N_R|-|P_R|\ge d$ and admits an injection from $P_R$ into $N_R$ matching each label to a subset. The verification is short.
\begin{itemize}
\item For $T=\{1\}$ the active triple $123$ would force $12,13$, and $124$ would force $12,14$. A drop thus requires both triples absent and no active positive meeting $T$. For $T=\{3\}$ the triple $123$ would force $13,23$. Again a drop requires no active positive meeting $T$. Take $R=T$ in either case and use symmetry for $2,4$.
\item For $T=[4]$ both triples together force all five positives. With just $123$ active among the triples, a drop requires $34$ active and $14,24$ absent, and is one. Use $R=\{4\}$. The other triple is symmetric.
\item Without active triples and with $T=[4]$ there are at most two active positives in a drop. Match them to distinct incident singletons among $1,2$ and take $R=T$ whenever possible. Failure of matching requires exactly $13,14$ or exactly $23,24$. All three remaining negatives are then active. Take $R=\{2\}$ or $\{1\}$ respectively, giving a drop of one.
\end{itemize}
Insert the \emph{old} index $i$ in precisely the arguments in $R$. Every positive increment is at most the negative increment matched to it by diminishing returns. At least $d$ unmatched negative increments are positive integers. Hence this old quadruple has signed sum at most the original sum minus $d$. It satisfies Ingleton by assumption, so the quadruple using $e$ does as well. If $d\le0$ the original inequality already suffices.
\end{proof}

\begin{corollary}[Natural matroid equivalence]\label{cor:expand41}
An integral polymatroid $h$ satisfies Ingleton if and only if its natural matroid does.
\end{corollary}
\begin{proof}
For each index $i$ add $h(\{i\})$ points by Lemma~\ref{lem:split41}, always using the original $i$. Write $D_i$ for these points and $D_J=\bigcup_{i\in J}D_i$. After any number of additions the value on old indices $S$ and new points $X$ is
\[
 \min_{J\supseteq S}\bigl(h(J)+|X\setminus D_J|\bigr).
\]
Indeed the next minimum in \eqref{eq:split41} charges one for the new point or requires $i\in J$. Restricting to the new points gives exactly the natural matroid formula of \cite{natural36}, with $S=\varnothing$. The singleton bounds give a matroid. On $D_L$ any minimizing $J$ may be enlarged to contain $L$, since adding an index $i\in L\setminus J$ costs at most $h(\{i\})$ and saves that many points. Its rank is therefore $h(L)$, so every violation transfers.
\end{proof}

\subsection{One fixed lattice and five fixed tests}

Let $P=\binom{I}2\cup\binom{I}3$ with the inclusion order, and let $\mathcal U$ consist of its upper sets. Define $U_j=\{s\in P:j\in s\}$ for $j\in I$. The number of upper sets is
\begin{equation}\label{eq:lattice41}
 |\mathcal U|=\sum_{A\subseteq\binom{I}2}2^{10-|N(A)|}=6212,
 \qquad N(A)=\{t\in\tbinom{I}3:\exists s\in A,\ s\subset t\}.
\end{equation}
Indeed the chosen pairs force exactly these triples. For a check, the number of unforced triples is the number of triangles in the graph with edge set $\binom I2\setminus A$. The $2^{10}$ summands have the following distribution.
\[
\begin{array}{c|rrrrrrrr}
 \text{Unforced triples}&0&1&2&3&4&5&7&10\\\hline
 \text{Pair selections}&388&290&195&70&40&30&10&1
\end{array}
\]

Let $\mathcal C$ be the cone of real functions $z$ on $\mathcal U$ with $z(\varnothing)=0$, monotonicity, submodularity and all Ingleton inequalities on quadruples of upper sets. The operations used here are ordinary union and intersection. A nonzero integral member is called indecomposable if it is not a sum of two nonzero integral members. For an integral $z$ the associated representation problem asks for spaces $V_s\subseteq K^{z(P)}$, $s\in P$, satisfying
\begin{equation}\label{eq:fixed41}
 \dim\sum_{s\in U}V_s\ge z(U)\quad(U\in\mathcal U),\qquad
 \dim\sum_{s\in U_j}V_s=z(U_j)\quad(j\in I).
\end{equation}
The total dimension is forced. The twenty spaces have no separate dimension prescriptions.

\subsection{Removing the modular directions}
For $s\in P$ let $I_s=P\setminus\downarrow s$ be the largest upper set omitting $s$. Its union with $\{s\}$ is also upper. Call $z$ \emph{tight} if all twenty last marginals
\[
       \delta_s=z(I_s\cup\{s\})-z(I_s)
\]
vanish. Write $\mathcal C_0$ for this subcone. Throughout, indecomposability in a cone means indecomposability in its integral monoid.

\begin{theorem}[The list]\label{thm:finite41}
Assertion (i) of Theorem~\ref{main} is equivalent to feasibility of \eqref{eq:fixed41} for every indecomposable integral point of $\mathcal C_0$. Each such point has $z(P)\le B$. If some problem in the list is infeasible, there is a natural matroid of rank at most $B$ on at most $20B$ points for which the five specified unions of groups cannot be interpolated.
\end{theorem}
\begin{proof}
\emph{From matroids to upper sets.} For any $z\in\mathcal C$ put $h(S)=z(\uparrow S)$ on all subsets of $P$. Upward closure preserves unions, and $\uparrow(S\cap T)\subseteq(\uparrow S)\cap(\uparrow T)$. Thus $h$ is a polymatroid. It satisfies Ingleton, which uses only unions. For integral $z$, Corollary~\ref{cor:expand41} gives an Ingleton matroid of rank $z(P)$ on at most $20z(P)$ points. Interpolate the five unions $D_{U_j}$ in it. Taking $V_s$ to be the span on the group $D_s$ gives \eqref{eq:fixed41}.

\emph{Back to arbitrary targets.} Suppose \eqref{eq:fixed41} is feasible for every integral $z\in\mathcal C$, and choose an Ingleton counterexample with as few points as possible. Its proper minors are Ingleton and interpolate. Choose a failing list reduced to five cyclic flats by \eqref{cycformula}. Lemma~\ref{inc} ensures that every point belongs to two or three flats of this reduced list. Write $E_s$ for the class with membership set $s$, allowing empty classes. For $U\in\mathcal U$ set
\[
 z(U)=\rho\left(\bigcup_{s\in U} E_s\right).
\]
The classes are disjoint, so taking these unions preserves both unions and intersections. Thus $z\in\mathcal C$. Use spaces from \eqref{eq:fixed41} but allow each point of type $s$ to use the entire space
\[
 W_s=\sum_{t\supseteq s}V_t .
\]
For any point set $X$ with occurring types $S$, the sum of its available spaces has dimension at least $z(\uparrow S)\ge\rho(X)$. Indeed on each target basis every subcollection now has at least as many available dimensions as elements. Rado's theorem \cite{rado} gives independent representatives for that basis, and a product of the resulting determinant polynomials gives one simultaneous choice. The $j$th test uses only spaces in $U_j$, so it has rank at most $z(U_j)$ and therefore exactly its target rank. This proves the first statement. Allowing all supersets in $W_s$ is essential to the upper-set reduction.

\emph{Removing private dimensions.} We can impose Ingleton on $\mathcal U$ using only rows with four nonempty exclusive parts over a common part. Indeed apply the disjoint reduction to the extension $h$ just defined, using only monotonicity and submodularity. For upper arguments the new common set, the union of the six pairwise intersections, is upper. The four enlarged arguments remain upper as well. An empty exclusive part gives an automatic inequality. Otherwise the ten unions are distinct. In these reduced rows every ground element occurs equally often on the two sides.

Subtract the modular function $U\mapsto\sum_{s\in U}\delta_s$ from $z$. The remainder is monotone, since on any upper-set step adding $s$ the marginal is at least $\delta_s$ by submodularity, and any inclusion can be traversed by such steps. Submodularity and the reduced Ingleton rows are unchanged. This gives an integral tight remainder for integral input. The modular part has an immediate solution by independent coordinate spaces. Solutions add by direct sums, and induction on $z(P)$ decomposes the tight part into indecomposables.

\emph{Bounding the list.} After removing the empty coordinate there are $6211$ coordinates. The twenty tightness rows are independent, as evaluation on the functions $U\mapsto\mathbf1_{s\in U}$ shows. Hence the dimension is at most $6191$. The cone is pointed by nonnegativity. On an extreme ray choose $6210$ independent active rows including those twenty equalities. Their norms are at most $\sqrt2$ for the equalities and $\sqrt{10}$ for the rest, by the distinctness just proved and the forms of the monotonicity and submodularity rows. A primitive integral ray direction is obtained from the signed maximal minors by division by the common divisor and choice of sign. Hadamard's bound gives
\[
                      (\sqrt2)^{20}(\sqrt{10})^{6190}
                      =2^{10}10^{3095}
\]
as a bound on every coordinate. Conic Carath\'eodory expresses any point as a nonnegative combination of at most $6191$ primitive directions. For an indecomposable integral point, a coefficient at least one permits subtraction of that direction and forces the remainder to be zero. Otherwise all coefficients are below one. Both alternatives give $z(P)\le B$. Enumerating bounded integral vectors, then checking all componentwise smaller splittings, produces the list.
\end{proof}

\begin{corollary}[Algebraically closed fields]\label{cor:acf41}
There is an algorithm deciding the unrestricted sufficiency assertion of Theorem~\ref{main} for algebraically closed fields of a specified characteristic, and also deciding it simultaneously for all algebraically closed fields. The positive characteristics for which the assertion holds form a finite or cofinite set of primes, cofinite precisely when it holds in characteristic zero.
\end{corollary}
\begin{proof}
One may enumerate all integral points of the tight cone with $z(P)\le B$, without recognizing indecomposability. Represent each $V_s$ by the column space of a square matrix of order $z(P)$, allowing zero columns. The required ranks in \eqref{eq:fixed41} are finite Boolean combinations of polynomial equalities and inequations on minors. Use effective quantifier elimination for algebraically closed fields on the finite conjunction of these existential sentences \cite[Section 9.2]{sturm41}. The quantifier-free sentence is a Boolean combination of tests of whether specified integers vanish. Away from the primes dividing any of the nonzero integers in this finite list, every test has its characteristic-zero value. Checking characteristic zero and these finitely many primes gives the simultaneous decision.
\end{proof}

This proves the equivalence of (i) and (ii) and the decision statement in Theorem~\ref{main}. It does not evaluate the resulting finite conjunction. This argument gives no descent to a smaller infinite field.

\subsection{What a positive decision would imply for linear rank inequalities}

\begin{proposition}[Boundary coordinates at five tests]\label{prop:positive41}
For a fixed infinite field $K$, the assertions of Theorem~\ref{main} are also equivalent to the following statement. Every integral Ingleton polymatroid on an arbitrary finite index set admits a dominating $K$-linear rank vector (the dimensions of sums of subspaces) exact on any prescribed five sets and on all singleton, co-singleton and total coordinates.

Consequently, assume that assertion (i) of Theorem~\ref{main} holds over $K$. Let $\sum_{S\ne\varnothing}c_S h(S)\ge0$ be valid for every $K$-linear rank function on an $m$-element set. If at most five distinct sets with $2\le |S|\le m-2$ have $c_S>0$, the inequality follows from submodularity, monotonicity, normalization and Ingleton.
\end{proposition}
\begin{proof}
For a matroid each singleton space in the proposed statement has dimension zero or one. A generator of each space, using zero for a loop, gives the required columns. Conversely, suppose the first assertion of Theorem~\ref{main} holds. Form the natural matroid of the integral Ingleton polymatroid $h$ on $I$. It satisfies Ingleton by Corollary~\ref{cor:expand41}. In each group $D_i$ choose $u_i=h(I)-h(I\setminus\{i\})$ points, and let $C$ be the union of the chosen points. In the natural matroid,
\[
 \rho(C\cup D_S)=h(S)+\sum_{i\notin S}u_i .
\]
Indeed in the minimum defining $\rho$ one can include all of $S$ in the minimizing index set without increasing the value, since the entire corresponding groups are present. Adding indices outside $S$ then raises the polymatroid term by at least the sum of their last marginals, covering the saving in point count.

Contract $C$. The remaining groups now have sizes $h(\{i\})-u_i$, their grouped rank is $h_0(S)=h(S)-\sum_{i\in S}u_i$, and every co-singleton has full grouped rank. The contraction is Ingleton. Apply the assumed five-test interpolation to the five unions of remaining groups, then span each group and restore the private dimensions by giving group $i$ an additional independent summand of dimension $u_i$. Group sizes give singleton equality, and total rank gives co-singleton equality before restoration. This proves the equivalence.

For the consequence, if a homogeneous inequality fails on the polymatroid cone with Ingleton imposed, rational polyhedrality gives an integral violation. Use the at most five positive interior coordinates as tests. All positive coordinates are preserved and all other coordinates can only increase, so the resulting linear arrangement still violates the inequality. The converse is immediate from validity of the axioms on linear ranks.
\end{proof}

\begin{remark}[Five variables versus five positive coordinates]
For comparison, expand the 24 inequalities in \cite[Section~2, (1)--(24)]{dfz} as right side minus left side, collecting equal ranks. Replace each conditional mutual information by
\[
 \mu(X,Y\mid Z)=h(XZ)+h(YZ)-h(Z)-h(XYZ).
\]
Counting distinct positive coordinates of sizes two and three gives
\[
\begin{array}{c|rrrr}
\text{Positive interior coordinates}&6&7&8&9\\\hline
\text{Number of displayed inequalities}&3&8&9&4 .
\end{array}
\]
For instance, (3) has positive interior support $AB,AD,BD,BC,ACE,CDE$. Thus none of those individual displayed inequalities meets the five-coordinate hypothesis. The count says nothing about cancellations in combinations or identifications of variables.
\end{remark}

\section{Three hyperplanes in arbitrary rank}\label{sec:threehyp84}
The next lemma separates the dimension calculation from the choice of columns. The extra ambient dimensions allow several tests to share linear relations. The same argument will certify the finite computations.
\begin{lemma}[A common section for the basis conditions]\label{lem:section42}
Let $M$ have positive rank $r$ and partition its points into nonempty blocks $P_s$ indexed by $s\in J$. Write $P_T=\bigcup_{s\in T}P_s$. In a $D$-dimensional space $V$ over an infinite field choose a subspace $W_s$ for each block. Suppose
\begin{equation}\label{eq:section42}
 \rho(P_T)\ \le\ r-D+\dim\sum_{s\in T}W_s
        \qquad(\varnothing\ne T\subseteq J).
\end{equation}
For each test $E_i$ suppose there is a subspace $U_i\le V$ of codimension at least $r-\rho(E_i)$ containing all $W_s$ with $P_s\cap E_i\ne\varnothing$. Then there is one rank-$r$ linear dominator exact at all these tests.
\end{lemma}
\begin{proof}
If $D<r$, add the same free $(r-D)$-space to the ambient space and every subspace. This makes $D=r$ and preserves the assertions. When $D=r$, any subset of any target basis has cardinality at most the rank of the union of its occupied blocks. Thus \eqref{eq:section42} gives Rado's condition~\cite{rado} for independent representatives. Simultaneous choices for all bases follow by multiplying their nonzero determinant polynomials.

Let $m=D-r>0$. We will use a common kernel of a variable linear map $L:V\to K^m$. First fix a target basis $B$. For each $e\in B$ write $W(e)$ for its block space. Fix $e_0\in B$ and append $m$ additional copies of $W(e_0)$ to the $r$ prescribed spaces. Rado's inequalities hold. For a subfamily involving original elements, apply \eqref{eq:section42} to its occupied blocks, which gives room for the original elements and $m$ more. For extra copies alone use the singleton block bound. Thus independent representatives $b_e\in W(e)$ can be chosen with
\[
 S_0=\Span\{b_e:e\in B\},\qquad S_0+W(e_0)=V .
\]
For each $e_0$ this is a nonempty open condition on the same product of vector spaces. A finite product of nonzero minors gives one choice satisfying it for every $e_0\in B$.

Choose a surjection $L_0$ with kernel $S_0$. For each $e$ there is a map $J_e:K^m\to W(e)$ with $L_0J_e$ invertible. The vectors
\[
 b_e(L)=b_e-J_e(LJ_e)^{-1}Lb_e
\]
belong to $W(e)\cap\ker L$ wherever defined. They are independent at $L_0$, hence on a nonempty open set of maps after clearing denominators. Intersect these conditions for all bases and require full rank for $L$ and maximal rank for its restrictions to the finitely many $U_i$. All are simultaneous over the infinite field. On $S=\ker L$ we then have
\[
 \dim(S\cap U_i)=\max(0,\dim U_i-m)\le \rho(E_i).
\]
For each basis we have proved the existence of independent choices in the fixed spaces $S\cap W(e)$. One more product of basis minors makes the columns simultaneous. All bases survive, so the represented rank dominates $\rho$, and the upper bounds on the tests force equality.
\end{proof}

\begin{theorem}[Three hyperplanes]\label{thm:threehyp84}
Let $M$ be an Ingleton matroid of rank $r$ and let $K$ be infinite. Any five tests of which at least three have rank $r-1$ admit a common dominating representation over $K$ exact on the five ranks. The dual statement holds for the complementary tests.
\end{theorem}

For instance, in any rank, if at most two active cyclic flats have codimension greater than one, membership in $\mathsf I_5(K)$ is equivalent to Ingleton. Indeed the cyclic-flat formula \eqref{cycformula} reduces any five tests to at most five such flats. This includes cases where the two exceptional codimensions grow independently. One can impose the corresponding hypothesis instead on the dual.

\subsection{Two restrictions of three forms}

\paragraph{Reduction.}
We prove Theorem~\ref{thm:threehyp84} by induction on $r$. Rank zero is vacuous. The case $r=1$ follows by representing loops by zero and all other points by one. Close the tests. Repetitions and automatic tests reduce to four-set interpolation \cite{four}. Write $H_1,H_2,H_3$ for the distinguished hyperplanes and $P,Q$ for the other flats.

Make the five flats incomparable as follows. For each of $P,Q$ strictly contained in another tested flat, add a separate fresh point $x$ freely and include it only in that smaller test $A$. The rank function on old sets is unchanged, with
\[
                \rho'(Xx)=\min\{\rho(X)+1,r\}.
\]
This preserves Ingleton by Lemma~\ref{lem:split41}. First adjoin a temporary index representing the entire ground set, then split off the point and forget the temporary index. The first step preserves all inequalities by evaluation on unions and the result is a matroid by the singleton bounds. Since $\rho(A)\le r-2$, the enlarged test is a proper flat. Old noncontainments persist and no other test contains its fresh point. To restore the original ranks proceed in decreasing order. For an original test $B$ strictly containing $A$, domination on $Bx$ and exactness on $B$ force $x$ outside its represented span. Subtracting one from the exact rank of $Ax$ restores that of $A$. Delete the fresh points at the end.

Simplify as in Lemma~\ref{inc}. Again any test that becomes independent is automatic, so we can assume all five remain active. A point in at least four tests can be contracted. If a distinguished hyperplane avoids it, that test becomes spanning, so four-set interpolation suffices. Otherwise the three distinguished tests retain hyperplane rank in the contraction and induction applies. Lift by Lemma~\ref{one}. Thus we may assume that every point belongs to at most three tests, the five flats are incomparable, and each of $P,Q$ spans with every $H_i$. The ranks $p,q$ of $P,Q$ may be anywhere from $2$ to $r-1$. No induction on the size of the extended ground set is required.

\paragraph{Restriction maps.}
Write $S=P\cup Q$, $s=\rho(S)$, $R=P\cap Q$, $c=r-s$, and $\lambda=p+q-s\ge\rho(R)$. Incomparability gives $s>\max(p,q)$. Subscripts indicate intersection with the corresponding hyperplanes, so $P_{12}=P\cap H_1\cap H_2$. Write $F_I=\bigcap_{i\in I}H_i$. Call a label $i$ saturated if $R_i$ is nonempty of rank $\lambda$. Then $R=R_i$ by flatness and no other label is saturated. In particular
\begin{equation}\label{eq:satone84}
             \rho(P_i Q),\ \rho(P Q_i)\le s-1
\end{equation}
by submodularity, since $\rho(P_i)\le p-1$ and $\rho(R_i)=\lambda$. Distinct $R_i$ have empty intersection. A pair $ij$ repeats on $P$ if $\rho(P_{ij})=p-1$. Then $P_i=P_j=P_{ij}$ by flatness, and $R_i=R_j=\varnothing$. At most one pair repeats on a given side. Use the same conventions on $Q$.

We specify an auxiliary arrangement by describing the restriction maps on the space $V$ spanned by three forms $e_i$. Normally these are independent. When $\rho(F_{123})=r-2$ they are three distinct directions in a plane, called the pencil case. In this case $F_{ij}=F_{123}$ for every pair, so no point in $P$ or $Q$ has two hyperplane labels.

We will realize the forms on an auxiliary space of dimension $D=r+3$. The point of the construction is to let two distinct hyperplanes induce the same hyperplane on a side precisely when their traces require it. We must control what these identifications do on the overlap and on points outside both sides. Given formal spaces $U,W$ of codimensions $r-p,r-q$ representing the two sides, each point uses the intersection of all spaces prescribed by its memberships, namely $U,W$ and the kernels of the corresponding forms. Write $b(T)$ for the codimension of the sum of these available spaces over a nonempty point set $T$. It equals the dimension of the intersection of their annihilators. By Lemma~\ref{lem:section42} it suffices to prove
\begin{equation}\label{eq:costthree84}
                            \rho(T)\le r-b(T).
\end{equation}

We construct the forms first, then verify \eqref{eq:costthree84} separately for sets inside $S$ and sets meeting its complement. The two verifications use the same restriction maps. One exceptional choice of maps is handled in Section~\ref{increment}.

For the independent case make the following adjustment. If
\[
                  \rho(P_{ij} Q_{ij})\ge s-1,
\]
regard $ij$ as repeated on \emph{both} sides. Indeed the two traces on $S$ agree, since their ranks are at most $s-1$ and the $H_i$ are flats. Both sides meet $F_{ij}$, since each trace by itself has rank at most $\max(p,q)-1\le s-2$, so this cannot conflict with a different repetition. Moreover $\rho(S F_{ij})\le r-1$ by submodularity. In particular, whenever this adjustment is not made for $ij$, we have
\begin{equation}\label{eq:insidepair84}
                        \rho(P_{ij}Q_{ij})\le s-2 .
\end{equation}

Let $L_P,L_Q$ be the kernels of restriction from $V$ to the two sides. On a side with no repetition take zero kernel. For a repetition use the line spanned by $e_i-e_j$. If the same pair repeats on both sides, use a common line when $\rho(SF_{ij})<r$, and otherwise choose $K(e_i-e_j)$ and $K(e_i-\alpha e_j)$ with $\alpha\in K\setminus\{0,1\}$. In the latter case $R=\varnothing$. To see this, suppose $ij=12$ and $R\ne\varnothing$. Put $A=P_{12}$, $B=Q_{12}$. Both repetitions are original, and $AR,BR$ span $P,Q$ respectively. Ingleton on $A,B,R,H_1$ gives
\[
 \rho(RH_1)\le (s-2)+p+q+2(r-1)
             -(p-1)-(q-1)-s-(r-1)=r-1,
\]
using \eqref{eq:insidepair84}. This contradicts $R_1=\varnothing$.

Take $L_R=L_P+L_Q$, adjoining also $e_i$ if $i$ is saturated. We postpone one case and its symmetric counterpart to the subsection on a one-dimensional increment. It has $s-q=1$ with a repetition on $Q$ alone and the remaining label saturated. In all other cases these data give a formal arrangement. Take an ambient direct sum
\[
  I_0\oplus U_0\oplus W_0\oplus C_0,\qquad
  (\dim I_0,\dim U_0,\dim W_0,\dim C_0)=(3+\lambda,s-q,s-p,c).
\]
Its dimension is $r+3$. Put $U=I_0\oplus U_0$, $W=I_0\oplus W_0$. These have the prescribed codimensions, and $U+W$ has codimension $c$. Embed $V/L_R$ into $I_0^*$, which has dimension at least three. To obtain kernel $L_P$ on $U$, embed $L_R/L_P$ in $U_0^*$, and extend this map from $L_R/L_P$ to $V/L_P$ by zero on a complement. Do the same for $L_R/L_Q$ in $W_0^*$. The required inequalities are
\[
 \dim L_R-\dim L_P\le s-q,\qquad
 \dim L_R-\dim L_Q\le s-p.
\]
Each difference is at most one unless a single repetition on the opposite side is accompanied by a saturated label. Then the relevant difference is two, which fits except in the postponed case. Indeed a saturated label cannot be in a repeated pair. The joint kernel on $U+W$ is $L_P\cap L_Q$, of dimension at most $c$ by the common-line rule. Embed this kernel into $C_0^*$ and extend linearly to $V$. Together these maps realize $V$ injectively in the ambient dual.

Write $X,Y,Z,O$ for the parts of $T$ in $P\setminus Q,Q\setminus P,R,E\setminus S$ respectively. Only the hyperplane labels common to each nonempty part need be retained. Indeed on either side in the independent case the nonzero restricted directions are independent after merging a repeated pair, whose two labels always occur together. On $R$ a repeated label cannot occur. In the pencil case each inside point has at most one label, and outside, two labels imply all three. There is one detail when a pencil direction vanishes on $R$. Then $R$ is contained in that hyperplane, so neither of the other two labels occurs there. These observations prove the common-label rule by intersecting annihilators within each part.

\subsection{The dimension test inside the union}

For $T$ entirely inside one side the bound follows directly. For instance if $X\ne\varnothing$, each independent common direction on $X$ adds one to the codimension $r-p$. When $Z$ is also present retain only directions whose restrictions belong to the span of the labels common on $Z$. Usually these are exactly the directions still common. In fact, saturation forces its own label on all of $R$, and in a pencil or with a repetition on this side the nonempty $X$ has at most one direction, which can vanish on $U\cap W$ in the presence of $Z$ only by saturation. A single common label gives rank at most $p-1$, and two distinct unmerged ones give at most $p-2$ by the definition of repetition.

There is one extra case. If $12$ repeats on $Q$ alone, the images of $e_1,e_2$ on $U\cap W$ coincide, and neither label occurs on $Z$. Thus $X\subseteq P_{12}$ gives one extra unit, the line of their difference. No third label occurs on $X$. Here
\[
 \rho(P_{12}Q)\le(s-2)+q-(q-1)=s-1,\qquad
 \rho(P_{12}R)\le(s-1)+p-s=p-1
\]
by \eqref{eq:insidepair84} and submodularity, intersecting $P_{12}Q$ with $P$ in the second step. This gives the required bound. Interchange the sides as needed. For $Z$ alone the base codimension is $r-\lambda$, increased by one only for a common nonsaturated label, as required.

Suppose now $X,Y$ are both nonempty and $O$ is empty. Denote by $A,B$ the spaces of common forms on $X,Y$ in $V/L_P,V/L_Q$ respectively, and by $A',B'$ their images in $V/L_R$. Put $C=V/L_R$ for empty $Z$, and otherwise take the span there of its common labels. A form on $U+W$ is a pair of forms agreeing on $U\cap W$. Thus
\begin{equation}\label{eq:paircost84}
 b(T)-c=(\dim A-\dim A')+(\dim B-\dim B')
                         +\dim(A'\cap B'\cap C).
\end{equation}
We check all contributions. In the following estimates a loss of $j$ means the bound $\rho(T)\le s-j$.

\paragraph{Independent forms with no repetition.}
Each ordinary label common on $T$ costs one. A saturated label $i$ costs one for each of $X,Y$ on which it is common. Two ordinary labels give \eqref{eq:insidepair84}, and one uses $S\cap H_j$ of rank at most $s-1$. For $i$ alone use \eqref{eq:satone84} or, if used twice, $\rho(P_iQ_i)\le s-2$ by subtracting $\rho(R)=\lambda$. One additional ordinary label $j$ cuts each of these bounds by one since the containing sets include $R$, which misses $H_j$. This exhausts the possibilities as each inside point has at most two labels.

\paragraph{One repetition or a common line.}
Suppose $12$ repeats on $P$ only. The contribution of label $3$ is exactly as in the preceding paragraph. Ignoring that label, $X$ can use only the merged direction or none. Both labels on $Y$ map to that same direction. Thus the cost from $1,2$ is
\[
 \mathbf 1_{Y\subseteq F_{12}}+
 \mathbf 1_{X\subseteq F_{12},\ Y\text{ has a common label in }\{1,2\},\ Z=\varnothing}.
\]
For the first unit use $P\cup Q_{12}$, of rank at most $s-1$ by adding $P$ to $P_{12}Q_{12}$ in \eqref{eq:insidepair84} and subtracting $p-1$. For the second alone use the common hyperplane, and for both use \eqref{eq:insidepair84}. If $Y\subseteq F_{12}$ then label $3$ can contribute only when saturated and used by $X$. In that event intersect $P\cup Q_{12}$ with $P_3\cup Q$, whose union with it spans $S$. If the second unit alone occurs, label $3$ can contribute only when saturated and used by $Y$. Intersect $P\cup Q_3$ with the common hyperplane, which cuts its rank since it does not contain $P$. These are the required additional losses. If the repetition uses a common line on both sides, the merged direction contributes only when common and $Z$ is empty. This gives the ordinary single loss and excludes any use of label $3$ on either side. Label $3$ by itself works as before.

\paragraph{Two lines for the same pair.}
Here $R$ is empty. Each of $X,Y$ using $12$ contributes one kernel unit. For $X$ alone use $P_{12}\cup Q$, of rank at most $s-1$ as above with the sides interchanged. The other case is symmetric and both use \eqref{eq:insidepair84}. Label $3$ can contribute only as a common label in place of both units.

\paragraph{Two different pairs.}
Let $A_0=P_{12}$, $B_0=Q_{23}$ be the repeated sets. Each side contributes at most one direction, with all three labels having the same nonzero image on $U\cap W$. No point of $R$ lies in any of the three hyperplanes. The only loss is one, when $Z$ is empty and both sides use a direction. Unless $X\subseteq P_3$, $Y\subseteq Q_1$, there is a common hyperplane. We record both crossing bounds needed here.
\begin{equation}\label{eq:crossingthree84}
            \rho(P_3 Q_1)\le s-1,\qquad \rho(R F_{13})\le r-1 .
\end{equation}
For the first apply Ingleton to $A_0,B_0,P_3,Q_1$. In \eqref{mutual}, bounding the union of the last two arguments, the first term is
\[
 \rho(A_0 B_0)-\rho(A_0)-\rho(B_0)\le s-1-(p-1)-(q-1),
\]
since $A_0 B_0\subseteq S\cap H_2$. The next two terms are mutual informations at most $p-1,q-1$, respectively, by monotonicity using $P,H_3$ and $H_1,Q$. For the second inequality apply the same argument to $A_0,B_0,R,F_{13}$, with the two mutual informations at most $p+q-s,r-2$, respectively.

\paragraph{A pencil.}
With no saturation, a loss requires a common label. With $i$ saturated, the two other labels $j,k$ restrict to the same direction up to scale on $U\cap W$. Each occurrence of $i$ on a side costs one, handled by the preceding saturation bounds. A further possibility is $X\subseteq P_j$, $Y\subseteq Q_k$, $Z=\varnothing$. Ingleton on $F_{123},R,P_j,Q_k$ gives
\[
 \rho(P_j Q_k)\le (r-1)-(r-2)-\lambda+(p-1)+(q-1)=s-1,
\]
using $R\subseteq H_i$. Interchanging $j,k$ covers the other order.

\subsection{Sets reaching outside the union}

Assume $O\ne\varnothing$ and let $D_0$ be the span in $V$ of its common labels. Now $b(T)$ is the dimension of the subspace of $D_0$ subject to the following conditions.
\begin{itemize}
\item if $X$ is present, the image in $V/L_P$ lies in $A$.
\item if $Y$ is present, the image in $V/L_Q$ lies in $B$.
\item if $Z$ is present, the image in $V/L_R$ lies in $C$.
\end{itemize}
This is just the intersection of annihilators. In particular a common direction supplied by an actual common label gives the usual rank loss. For independent ambient forms the bound for $j$ actual common labels is $r-j$, by the absence of a pencil. For a pencil the bound is $r-\min(2,j)$. In the pencil case the inside constraints from $X,Y$ are single directions or zero if present. A nonempty $Z$ also allows only a common direction or zero, since saturation kills precisely its own direction and excludes both other labels there. Thus the ordinary bounds suffice. For independent forms without repetitions they suffice as well, since when $Z$ is present its allowed directions are exactly the common labels there, including any saturated label.

For a repetition on $P$ at $12$ write $D_{12}=\Span(e_1,e_2)$ and $l=L_P\subset D_{12}$. The restriction imposed on $D_{12}$ by $X$, when present, is the whole plane if $X\subseteq P_{12}$, and $l$ otherwise. This simple rule also applies on the other side for its repeated pair. The following checks include empty inside parts.

\paragraph{One repetition or a common line.}
For $12$ on $P$ only, the condition of $Z$, if present, permits just $l$ in $D_{12}$. The conditions on this plane coming from $O,Y$ are coordinate subspaces. Thus apart from actual common labels the only possible cost is a single line $l$, requiring $O$ and any present $Y$ to be in $F_{12}$. Hence $T\subseteq P\cup F_{12}$, of rank at most $r-1$ since $\rho(P_{12})=p-1$. For a common line the same check gives $T\subseteq S\cup F_{12}$ of rank at most $r-1$ by the common-line rule. In both cases label $3$ contributes independently only when common, and cuts this bound by one because $H_3$ does not contain $P$.

\paragraph{Two lines for the same pair.}
There is no $Z$. When $X,Y$ both impose their distinct lines the intersection in $D_{12}$ is zero. If just one line is imposed, say on $X$, then a contribution requires $O$ and any present $Y$ to lie in $F_{12}$. Use $P\cup F_{12}$ as above. In every other case only actual common labels occur. The check for label $3$ is unchanged.

\paragraph{Two different pairs.}
Use the notation of \eqref{eq:crossingthree84}, with $l_{12}=K(e_1-e_2)$ and $l_{23}=K(e_2-e_3)$. On $X$ the possibilities, when present, are
\[
             D_{12},\quad l_{12}+K e_3,\quad l_{12}
\]
according as $X$ uses $12$, uses $3$, or has no common direction. On $Y$ they are $D_{23}, l_{23}+K e_1,l_{23}$ in the corresponding order, with $D_{23}=\Span(e_2,e_3)$. A present $Z$ imposes the plane $l_{12}+l_{23}$.

If both $X,Y$ are present, the intersection before imposing $O,Z$ is given below.
\[
\begin{array}{c|ccc}
 &D_{23}& l_{23}+K e_1 & l_{23} \\
\hline
 D_{12}&K e_2 & K e_1 & 0 \\
 l_{12}+K e_3 &K e_3&K(e_1-e_2+e_3)&0 \\
 l_{12}&0&0&0
\end{array}
\]
Every nonzero entry is killed by a present $Z$. Indeed $l_{12}+l_{23}$ is the plane of coordinate sum zero, whereas each indicated generator has sum one, even in characteristic two. The middle line in the middle row survives $O$ only for $O\subseteq F_{123}$. To include this outside part in the first crossing, put $N=F_{123}$. Ingleton on $A_0 N,B_0 N,P_3 N,Q_1 N$ yields
\[
                     \rho(P_3 Q_1 N)\le r-1 .
\]
Indeed the first positive term is at most $r-1$ by $H_2$. The next two mutual informations are bounded by $\rho(PN)-1,\rho(QN)-1$ using $PN,H_3$ and $H_1,QN$. Subtract $\rho(A_0 N),\rho(B_0 N)$, which are at least $\rho(PN)-1,\rho(QN)-1$ by submodularity. This pays for the middle entry.

If only $X$ is present among $X,Y$, then without $Z$ the one-repetition check applies. With $Z$ the intersection before imposing $O$ is $l_{12}$ for each of the three choices on $X$. A loss thus places $T$ in $P\cup F_{12}$ as required. Use the symmetric argument for $Y$.

Finally, when only $Z$ is present inside, a nonzero intersection requires $O$ to have at least two common labels. For precisely two use $P\cup F_{12}$ or $Q\cup F_{23}$ or the second crossing in \eqref{eq:crossingthree84}. For three one needs $\rho(R F_{123})\le r-2$. Put $S'=S\cup F_{123}$, of rank $s'$. Inside $S'$ the traces of $H_1,H_2$ have intersection of rank at most $s'-2$. Indeed both have rank at most $s'-1$ and they differ, since the nonempty $Q_{23}$ misses $H_1$. Similarly for $H_2,H_3$, using $P_{12}$. The sets
\[
      P\cup (S'\cap F_{12}),\qquad Q\cup(S'\cap F_{23})
\]
therefore have ranks at most $s'-1$ by the repeated-pair ranks. Their union is $S'$ and their intersection contains $R F_{123}$. Submodularity gives the required bound. With no inside part the ordinary ambient bound suffices.

\subsection{A one-dimensional increment}\label{increment}

We finish the exceptional case postponed above. Suppose $s-q=1$, $12$ repeats only on $Q$ and $3$ is saturated. Then $\lambda=p-1$, and
\[
          P_3=R,\qquad P_{12}=\varnothing .
\]
Indeed $R\subseteq P_3$ has rank $p-1$ and $P_3$ is a proper flat in $P$. A point of $P_{12}$ would lie outside $Q$ by the incidence restriction, and would raise the rank of $Q_{12}$ from $q-1$ to at least $q=s-1$, forcing a common repetition. Thus points of $P\setminus Q$ can have at most one label, either $1$ or $2$.

Use the same independent ambient forms with $l=e_1-e_2$, but now set
\[
          L_Q=K l,\qquad L_R=\Span(l,e_3),\qquad L_P=K(l+e_3).
\]
The last kernel allows the two-dimensional restrictions on $P$ to agree with the restrictions on $R$ with just one extra dimension. The two required kernel differences are both one and the joint kernel is zero. The three restricted directions on $P$ are pairwise distinct, so the common-label rule remains valid.

If $X$ is empty, none of the computations use $L_P$, so the one-repetition checks apply as before. Suppose $X$ is present. For $T\subseteq P$, the only possible cost beyond $r-p$ is a common label on $X$ with $Z$ absent. For $X,Y$ both present and $O$ empty, \eqref{eq:paircost84} gives a kernel contribution of one exactly when $Y\subseteq Q_3$. In that case use $\rho(P Q_3)\le s-1$ from \eqref{eq:satone84}, and the image term vanishes. Otherwise a positive image term requires $Y\subseteq Q_{12}$, a common label on $X$ and empty $Z$. The actual common hyperplane suffices.

Assume $O$ is present. On $X$ the allowed subspace of $V$ is $K(l+e_3)$ if no label is common there, and $\Span(l+e_3,e_i)$ if $i=1$ or $2$ is common. We will use
\begin{equation}\label{eq:extra3hyp84}
        \rho(P Q_3 F_{123})\le r-1,\qquad
        \rho(P_1 F_{23}),\ \rho(P_2 F_{13})\le r-1 .
\end{equation}
Indeed $Q_3 F_{123}$ lies in the intersection of $Q F_{12}$ and $H_3$, of rank at most $r-2$ since $Q F_{12}$ has rank at most $r-1$ and contains $Q$. Adding $P$ costs at most one since $R\subseteq Q_3$. For the next bound use Ingleton on $Q_{12},R,P_1,F_{23}$. The first term after subtracting the two individual ranks is at most $q-(q-1)-(p-1)$. The two mutual informations are at most $p-1,r-2$, using $H_1,P$ and $H_2,H_3$. This gives $r-1$, and the last bound is symmetric.

A present $Y$ permits $\Span(e_1,e_2)$ for $Y\subseteq Q_{12}$, $L_R$ for $Y\subseteq Q_3$, and $K l$ otherwise. In the first case the intersection with the constraint on $X$ can give only an actual common direction, killed by a present $Z$. In the last case the intersection is zero. In the middle case, or whenever $Z$ is present without $Y$, at most $K(l+e_3)$ remains. It requires $O\subseteq F_{123}$ and the first bound of \eqref{eq:extra3hyp84} applies. The same bound handles the line alone when $Y,Z$ are absent. For the remaining plane $\Span(l+e_3,e_1)$ with $Y,Z$ absent, intersecting with a proper coordinate space gives at most $K e_1$ or $K(e_2-e_3)$. Use $H_1$ or the second bound of \eqref{eq:extra3hyp84}. Keeping the entire plane requires $O\subseteq F_{123}$, and intersecting $P F_{123}$ with $H_1$ cuts its rank by one since $P$ is not contained in $H_1$. For $\Span(l+e_3,e_2)$ the corresponding residual line is $K(e_1+e_3)$, handled by the bound on $P_2 F_{13}$. This finishes the check.

This completes \eqref{eq:costthree84} for every nonempty $T$. Lemma~\ref{lem:section42} now proves Theorem~\ref{thm:threehyp84} and hence Theorem~\ref{positive}(a).\hfill$\square$

\subsection{Promoting tests along chains}

\begin{corollary}[Unit rank jumps]\label{cor:promote84}
Close the five tests in an Ingleton matroid and mark each test $A$ for which either $\rho(A)=r-1$ or another test $B$ satisfies
\[
                      A\subset B,\qquad \rho(B)=\rho(A)+1 .
\]
If at least three tests are marked, all five are simultaneously exact in one dominating representation over any infinite field. The same holds on applying this criterion to the complementary tests in the dual. In particular, if a family of five distinct proper flats fails, at least three must each have codimension at least two and have no tested flat one rank above them containing them.
\end{corollary}
\begin{proof}
For each marked $A$ below rank $r-1$ fix one such $B$, and adjoin a separate set $D_A$ of $r-\rho(B)$ fresh points, one free extension at a time as at the beginning of this section. The enlarged matroid remains Ingleton of rank $r$. On the enlarged ground set replace each of these tests $A$ by $A D_A$. Its rank is $r-1$, whereas $B D_A$ has rank $r$. These two equalities concern the original $A,B$ and the indicated new points only. They remain true even if $B$ itself is also to be replaced.

Apply Theorem~\ref{thm:threehyp84} and recover the original ranks in decreasing order. At the step for $A$, the original $B$ has its exact rank. Domination on $B D_A$ forces the new points of $D_A$ to be independent modulo the represented span of $B$, hence also modulo that of $A$. Subtracting $|D_A|$ from the represented rank of $A D_A$ recovers $\rho(A)$. After all the steps, delete every new point. The original ground set still has full rank by domination.
\end{proof}

For example, four nested tested flats of successive ranks and an arbitrary fifth set always admit interpolation on an Ingleton target, even if all four ranks are far from the ambient rank. Three lower tests may also use the same upper flat, so the criterion is not confined to chains.

\section{The size and ranks of a minimal failure}\label{counts}
Assume the hypotheses and notation of Lemma~\ref{inc}. The dual tests have ranks $b_i=k+a_i-s_i$, where $s_i=|E_i|$ and $k=n-r$. Both orientations have test ranks at least two by simplicity and activity. Each has at most two hyperplanes by Theorem~\ref{thm:threehyp84}.

\subsection{Multiplicity bounds}
For the ten pairs $ij$ in lexicographic order use
\begin{equation}\label{eq:y42}
 0\le y_{ij}\le\min_{h\notin\{i,j\}}(a_h-1),\qquad
 y_{ij}=0\quad\text{if }\min(a_i,a_j)=2 .
\end{equation}
Indeed the triple class is an independent flat strictly inside each of the three cyclic flats containing it when nonempty. If $y_{ij}>0$, the dual coloop rule excludes nesting of $E_i,E_j$, while \eqref{eq:small41} requires their intersection to have rank at least two. This excludes a rank-two member.

Put $g_{ij}=\sum_{uv\cap ij=\varnothing}y_{uv}$, with $L_{ij}$ the largest of these three summands, and put $u=\min(a_i,a_j)$. Here $uv,ij$ stand for unordered pairs of labels. Suppress the indices on $g,L$. The remaining bounds are
\begin{align}
 L+\mathbf1_{L<g}&\le u-\mathbf1_{a_i=a_j},\label{eq:ycut42}\\
 \max(0,2\mathbf1_{y_{ij}>0}-g)
 \ \le x_{ij}&\le\max\{0,u-1-\max(\min(2,g),L)\}.\label{eq:x42}
\end{align}
The largest triple class is a flat, so any additional point among the $g$ raises its rank. Two distinct equal-rank flats have a proper intersection. This proves \eqref{eq:ycut42}. When $x_{ij}>0$, the intersection is proper in both flats and these $x_{ij}$ points are coloops there. The other $g$ points have rank at least $\max(\min(2,g),L)$. This proves the upper bound, and $x_{ij}+g=f_{ij}$ gives the lower bound.

\begin{proposition}\label{size}
Every minor-minimal failure among Ingleton matroids satisfies
\[
                     n\le 10\min(r,k)-29.
\]
\end{proposition}
\begin{proof}
For each pair,
\[
 x_{ij}+\tfrac13g_{ij}\le x_{ij}+L_{ij}\le\min(a_i,a_j)-1.
\]
For positive $x_{ij}$ use its coloop contribution in a proper intersection. Otherwise use independence of each triple class in a cyclic flat. In the sum each triple class is counted three times before division by three. At most one pair consists of two hyperplanes. Thus $n\le9(r-3)+(r-2)$. Apply the same argument in the dual.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{main}]
If (i) fails then a failed problem in Theorem~\ref{thm:finite41} gives an Ingleton target of rank at most $B$ failing interpolation. Take a minor of this target with fewest points among the failing minors. Its rank is still at most $B$, and Proposition~\ref{size} bounds its size by $10B-29$, contradicting (iii). The implication from (i) to (iii) is immediate. The small minor and the natural matroid in Theorem~\ref{thm:finite41} need not be the same target.
\end{proof}

\subsection{Why an intermediate test rank is necessary}
\begin{lemma}\label{lines}
In each orientation of Lemma~\ref{inc} some test has rank strictly between two and the hyperplane rank. In particular $\min(r,k)\ge5$.
\end{lemma}
\begin{proof}
Work in either orientation. Rank at most three is excluded by the active rank bounds and Theorem~\ref{thm:threehyp84}. Suppose the tests consist of $m\ge3$ lines (rank-two flats) and $h=5-m$ hyperplanes. By \eqref{eq:y42} every occupied triple must contain all lines. If there is one, then $m=3$ and their triple intersection is a single point. Let $i,j$ denote the hyperplanes. No point can lie on just two lines, since two distinct lines meet in at most one point. Thus $m_{ij}=1$. Yet $f_{ij}=x_{ij}\ge2$ by \eqref{eq:small41}, forcing $m_{ij}\ge2$ by the same formula. Hence all points have exactly two labels.

Any pair involving a line meets in at most one point, by non-nesting for an occupied pair. Each line contains at least three points by simplicity and cyclicity. Join two line labels when their lines meet. The resulting graph has minimum degree at least $m-2$. We construct model two-spaces in $K^r$ with a designated direction for each edge. For any selection of whole lines and edge points, the dimension of their model span will be at least their target rank.

If the graph has a triangle, its three lines lie in a flat of rank three. Indeed the third contains two distinct points of the span of the first two. Any line outside that flat could meet at most one of the three, and there is at most one further test available to it. This contradicts the three-point minimum. Model all lines by distinct two-spaces in a common three-space with no three concurrent in a nonzero direction. For example use the kernels of $(1,t,t^2)$ for distinct $t\in K$. The Vandermonde determinant is nonzero for every three parameters. Choose their pair intersections as the designated directions. Two whole lines span the three-space. With one whole line a point off it increases dimension. With points alone distinct pairs give distinct directions. Among three distinct edges some two share a label since there are at most five labels. Those points span that line, and the third either lies on it in the target or supplies dimension three in the model. This proves the assertion by choosing a target basis from the selection.

Without a triangle the graph is a path on three vertices or a four-cycle. Indeed on four vertices minimum degree two forces a cycle, and on five vertices adjacent vertices of degree at least three would share a neighbor. Realize the lines as the coordinate two-spaces on the successive edges of a path with three edges or a cycle with four edges, using four coordinate axes. The common endpoints designate the shared points. For each terminal endpoint of the path choose another target point on its line. The target lines are spanned by their two endpoints. Every selected union therefore has rank at most the number of coordinate axes used, as desired.

To incorporate the $h$ hyperplanes take $K^r\oplus K^h$. Take singleton blocks. Give each point a base space in $K^r$ and all extra axes except those indexed by its hyperplane labels. For a line pair its base is the designated direction, for a line and hyperplane the entire model line, and for two hyperplanes all of $K^r$. The test spaces have dimensions $2+h$ for a line and $r+h-1$ for a hyperplane.

For any nonempty set $T$ the right side of \eqref{eq:section42} is the dimension of its base sum minus the number of common hyperplane labels. With none, replace each line--hyperplane point by its whole line, which can only increase target rank, and apply the model property. If $T$ has a point on two hyperplanes its base sum is full, and one or two common hyperplanes give the required rank bounds by distinctness. Otherwise, with a common hyperplane, all points have a line and that hyperplane as labels. The union of the corresponding target lines contains a point outside that hyperplane by non-nesting. Thus its rank exceeds $\rho(T)$ by at least one. The model property again suffices. Apply Lemma~\ref{lem:section42} to contradict failure.
\end{proof}

\section{Subspace certificates for prescribed tests}\label{normal}
The common section of Lemma~\ref{lem:section42} allows us to solve for the relations among the normal spaces before choosing any representing columns. The key issue is which relations must be introduced. A relation can solve several rank constraints simultaneously, but the quotient can also create new intersections. We give a criterion that accounts for both effects.

\subsection{Successive quotients of the normal spaces}

Let $M$ be an ordinary matroid of positive rank $r$ with tests $E_i$, $i\in I$, and write $\rho$ for its rank function. For each $s\subseteq I$ let $P_s$ consist of the points contained in precisely the tests indexed by $s$. Let $J$ be the set of occupied types, with $P_T=\bigcup_{s\in T}P_s$ for $T\subseteq J$. Put
\[
 c_i=r-\rho(E_i),\qquad F=\bigoplus_{i\in I}F_i,\qquad
 F_i=K^{c_i},\qquad F_s=\sum_{i\in s}F_i .
\]
Here $F_i$ is the summand for one label and $F_s$ is the sum for a type. In a quotient $\pi:F\to V$ that is injective on each $F_i$ set
\[
 J_T(\pi)=\bigcap_{s\in T}\pi(F_s),\qquad
 e_T(\pi)=\dim J_T(\pi)+\rho(P_T)-r \qquad (\varnothing\ne T\subseteq J).
\]
Call $T$ deficient if $e_T(\pi)>0$.

\begin{theorem}[Adaptive quotient criterion]\label{thm:quot83}
Over an infinite field the following procedure has a successful sequence of choices exactly when one linear dominator is exact on the prescribed tests. Start at the identity of $F$.
\begin{enumerate}
\item If no $T$ is deficient, stop successfully.
\item Select \emph{any} deficient $T$ and factor $V$ by an $e_T(\pi)$-dimensional subspace of $J_T(\pi)$ disjoint from each $\pi(F_i)$. A branch with no such subspace fails. Repeat with the resulting quotient.
\end{enumerate}
The order of selecting deficient families may depend on the previous choices. Every branch terminates after at most $\sum_i c_i-\max_i c_i$ dimension losses for a nonempty list. At a step with chosen family $T$ one may lift the new relations to $F_s$ for \emph{any} chosen $s\in T$. Thus for five tests in a minimal failure of Lemma~\ref{inc} all proposed relations may be sought on at most three labels.
\end{theorem}
\begin{proof}
If no family is deficient take in $V^*$ the spaces $W_s=\pi(F_s)^\perp$ and $U_i=\pi(F_i)^\perp$. Then $W_s\subseteq U_i$ for $i\in s$, the codimension of $U_i$ is $c_i$, and
\[
 \dim\sum_{s\in T}W_s=\dim V-\dim J_T(\pi).
\]
These are exactly the hypotheses of Lemma~\ref{lem:section42}.

Conversely, in a rank-$r$ witness identify each $F_i$ with the annihilator of the span of $E_i$. Adding these maps gives a linear map $L:F\to (K^r)^*$ injective on every label. The intersection $\bigcap_{s\in T}L(F_s)$ annihilates all columns on $P_T$, hence has dimension at most $r-\rho(P_T)$. If $L$ factors through the present quotient as $B\pi$, then $B(J_T(\pi))$ lies inside that intersection. Thus $\ker B\cap J_T(\pi)$ contains a subspace of dimension $e_T(\pi)$ whenever $T$ is deficient. This choice preserves factorization and injectivity on each label. Induction proves success for any selection rule. Each step drops dimension and the surviving space must contain an injective image of each label. Finally, a basis of the chosen subspace can be lifted inside $F_s$ since $J_T(\pi)\subseteq\pi(F_s)$. The lifts are independent modulo the preceding relations. The last assertion uses the two- or three-test incidence reduction of Lemma~\ref{inc}.
\end{proof}

The criterion gives a finite bound on the depth of the recursion. Over an infinite field the choices at an individual step can still range over a positive-dimensional family. One can decide immediately whether the current step admits a choice. For $J'=J_T(\pi)$ it is necessary and sufficient that
\[
 \max_{i\in I}\dim(J'\cap\pi(F_i))\le r-\rho(P_T).
\]
Indeed an $e_T(\pi)$-space in $J'$ can avoid each individual intersection precisely under this bound, and a finite product of minors gives simultaneous avoidance. This local condition does not guarantee that all later steps succeed.

\subsection{Relations on disjoint coordinates}
We write $D_t=\bigcap_{i\in t}E_i$ and $B_t=\bigcup_{i\in t}E_i$ for nonempty label sets $t$, using $ij$ for $\{i,j\}$.
A large class of quotient certificates has a direct combinatorial description.
In particular, it requires no computations with coefficients, even when the
field has small characteristic.

\begin{theorem}[Partitions induced by missing labels]\label{thm:parts84}
Use the notation of Theorem~\ref{thm:quot83}. Choose a multiset $\mathcal A$
of subsets $A\subseteq I$, each of size at least two. Suppose
\[
 b_i=c_i-\#\{A\in\mathcal A:i\in A\}\ge0.
\]
For each occurrence of $A$ impose a relation with one nonzero coefficient on
one coordinate at each $i\in A$, using fresh coordinates for every occurrence.
Let $\pi$ be the quotient by these relations. For $\varnothing\ne T\subseteq J$
let $k_A(T)$ be the number of connected components, counting isolated vertices,
of the graph on $A$ in which $i,j$ are joined if some $s\in T$ omits both.
Then
\[
 \boxed{\displaystyle
 \dim J_T(\pi)=
 \sum_{i\in\bigcap_{s\in T}s} b_i
       +\sum_{A\in\mathcal A}(k_A(T)-1).}
\]
In particular this quotient succeeds precisely when the right side plus
$\rho(P_T)$ is at most $r$ for every nonempty $T$.
\end{theorem}
\begin{proof}
Every label maps injectively, since a nontrivial linear combination of
relations uses coordinates on at least two labels. The ambient quotient
splits as a direct sum of the unused coordinates and one summand for each
relation. Each $\pi(F_s)$ respects this splitting. After diagonal rescaling
the summand for $A$ is $K^A/K\mathbf1$. In it the image of the coordinate
space on $s\cap A$ consists of classes of functions constant on $A\setminus s$.
This condition is vacuous for at most one omitted label. Taking all $s\in T$
forces precisely constancy on the connected components above. Factoring
out the constant functions subtracts one dimension. The unused coordinates
contribute the first term. Apply Theorem~\ref{thm:quot83}.
\end{proof}

One can test this criterion without listing the $2^{|J|}-1$ families.
For each relation choose a partition of $A$. Request that every type omit
labels of $A$ inside at most one block of the partition. The requested
dimension is the number of blocks minus one. For each unused label one
may also request membership in every type, contributing $b_i$. Keep all
types satisfying the combined requests. If any remain, check their union
against $r$ minus the sum of the contributions. Necessity follows because
the actual component partitions refine the requested ones. Conversely,
given $T$, request its component partitions and all its common labels.
The resulting family contains $T$ and charges its full dimension, so
monotonicity gives the claim. For a pair relation the positive request
gives $B_{ij}$. For a triple relation let $Z$ be the union of the three
pairwise intersections of tests in the triple. The possible positive
requests give $Z$ with contribution two or $Z\cup E_i$ with contribution
one for any label $i$ of the triple. Repeated identical relations can
use the same partition, since their component partitions coincide.

\section{Exhaustive verification of the bounded cases}\label{check}
We now prove Theorem~\ref{positive}(b). Take a smallest failure within its stated range, which is closed under taking minors and duals. Orient it so that $r\le k$. Lemma~\ref{lines} leaves $r=5$ with arbitrary $k\ge5$, or
\[
 (r,k)\in\{(6,6),(6,7),(6,8),(7,7),(6,9),(7,8)\}.
\]
The calculation enumerates necessary data. Every possible target induces a tuple. Every surviving branch of each tuple either contradicts a necessary inequality or yields spaces satisfying Lemma~\ref{lem:section42}. No representability assumption about the target enters.

\subsection{Generating the incidence tuples}
Sort $a=(a_i)$ in nondecreasing order. Generate $y$, then $x$, from \eqref{eq:y42}--\eqref{eq:x42} in lexicographic order of pairs on $0,1,2,3,4$. Retain the largest $(y,x)$ under permutations preserving $a$. Compute $n=\sum_{ij}(x_{ij}+y_{ij})$ and the sizes and dual ranks by membership. Work in both orientations, exchanging $x,y$ and $f,m$ in the dual. In each require the ranks to lie between two and the hyperplane rank and to include a strictly intermediate value. For reproducibility the programs keep the weaker cutoff of at most \emph{three} hyperplanes, allowing extra tuples. Require distinct tests, non-nesting for occupied pair classes, \eqref{eq:small41}, \eqref{eq:pair41} and the first bound of \eqref{eq:triple41}. The rank-five program also imposes the second bound of \eqref{eq:triple41} in both orientations.

In rank five use $n\ge10$ with no upper cutoff. The bounds on the twenty multiplicities already make the enumeration finite. Both orientations are allowed at $n=10$. The resulting counts are
\[
\begin{array}{c|rrrrrrr}
\toprule
 n&10&11&12&13&14&15&16\\
 \text{Tuples}&7&347&1505&2861&3500&3070&2011\\
\midrule
 n&17&18&19&20&21&22&23\\
 \text{Tuples}&1049&437&162&49&15&3&1\\
\bottomrule
\end{array}
\]
All other sizes have zero candidates. The six remaining rank pairs are handled at their prescribed sizes. Only at $(7,7)$ do we drop a tuple when the sorted dual ranks precede $a$, since its dual is then already covered. The generated counts, before this optional step, are
\[
\begin{array}{c|rrrrrr}
\toprule
 (r,k)&(6,6)&(6,7)&(6,8)&(7,7)&(6,9)&(7,8)\\
\midrule
 \text{Tuples}&20{,}556&142{,}232&436{,}915&1{,}838{,}939&927{,}043&8{,}618{,}487\\
\bottomrule
\end{array}
\]
A tuple describes no ranks on partial blocks. These are unnecessary. All points in a block can use the same space while receiving different columns. In particular the target points need not be clones.

\subsection{Rank five}
\paragraph{Bounds from the matroid.}
Store a table $F$ of exact ranks of flats, initially the empty set, ground set, tests and triple intersections. For a pair intersection put
\[
 H_{ij}=\min\big\{f_{ij},a_i-\mathbf1_{F_{ij}\ne E_i},
                            a_j-\mathbf1_{F_{ij}\ne E_j}\big\}.
\]
If this upper bound agrees with the largest of $l_{ij}$ and the three lower bounds from triple flats in \eqref{eq:triple41}, enter the pair flat in $F$ as well. For every set $Z$ use the following lower bound $\ell(Z)$, taking the maximum of all applicable expressions.
\begin{align*}
 &\min(2,|Z|),\qquad 5-|E\setminus Z|+\min(2,|E\setminus Z|),\\
 &F(P)+\mathbf1_{P\ne Z}\quad(P\in\operatorname{dom}F,\ P\subseteq Z),\\
 &l_{ij}+\mathbf1_{F_{ij}\ne Z}\quad(F_{ij}\subseteq Z).
\end{align*}
These follow from simplicity, cosimplicity and flatness. Enlarge $Z$ repeatedly by any $P$ in $F$ with $\ell(Z\cap P)\ge F(P)$. The result $\widehat Z$ lies in the closure of $Z$ and has the same rank. Indeed the intersection already spans $P$ at each step.

Keep a table $G$ of upper bounds, starting with $F$ and all $H_{ij}$. Entries can only decrease. The verifier uses the following implications, with $P$ an exact flat in the first rule.
\begin{align*}
 X\not\subseteq P &\ \Longrightarrow\ \rho(X\cap P)\le G(X)-1,\\
 \rho(\widehat{X\cup Y})&\le G(X)+G(Y)-\ell(X\cap Y),\\
 G(X),G(Y)\le4,\quad \ell(\widehat{X\cup Y})\ge5
   &\ \Longrightarrow\ \rho(X\cap Y)\le3.
\end{align*}
The first follows by adding a point outside $P$, and the other two by submodularity. An upper bound below $\ell$ rules out the tuple. For a required inequality $\rho(Z)\le h$ we can always use
\[
 U(Z)=\min_{X\in\operatorname{dom}G}\big(G(X)+|Z\setminus X|\big),\qquad
 L(Z)=\ell(\widehat Z).
\]
As a final check we allow $Z=CD$ and pairwise disjoint $A,B,C,D$. It suffices that
\begin{equation}\label{eq:last42}
 \begin{split}
 &U(AB)+U(AC)+U(AD)+U(BC)+U(BD)\\
 &\hspace{12mm}{}-L(A)-L(B)-L(ABC)-L(ABD)\ \le h.
 \end{split}
\end{equation}
This is the only additional rank rule needed here. It follows immediately from Ingleton. We try single blocks for $A,B,C$ and the remaining part of $Z$ for $D$. No completeness of this choice of quadruples is required.

\paragraph{Linear data and integer checks.}
Give each coordinate $j$ a set $Z_j$ of blocks on which it vanishes. Start with $5-a_i$ coordinates assigned to $E_i$ for each $i$, in order. A template is a list of these sets and a zero-one matrix $R$ of homogeneous equations on the coordinates. In $m$ coordinates put
\[
 V=\ker R,\quad D=m-\#\text{rows}(R),\qquad
 W_s=V\cap\bigcap_{j:P_s\subseteq Z_j}\ker e_j^* .
\]
Here $e_j^*$ is the $j$th coordinate form. Define $U_i$ by imposing on $V$ the forms for which $E_i\subseteq Z_j$. Thus $U_i$ contains every required $W_s$. Check independent rows for $R$, and rank at least $\#\text{rows}(R)+5-a_i$ on adjoining to $R$ all the coordinate forms for $U_i$.

All rank lower bounds on integer vectors use elimination with unit pivots only. Reduce a vector by the previous pivot rows, and keep it only if some remaining coefficient is $1$ or $-1$, normalizing its sign. The retained rows have a triangular unit minor after ordering pivot columns. Thus the bound is valid over every field, including in characteristic two. To produce vectors in $W_s$, solve the retained equations by back substitution with one free variable set to one and the others zero, once per free variable. Check each vector against \emph{all} the original equations over the integers before using it. No equality of nullities across characteristics is needed.

For each nonempty collection $T$ of blocks accumulate a unit-pivot lower bound $d_T$ on the rank of the available vectors in its union. The verifier builds these lists by adding the last block to a previously computed list. Test the upper bound
\begin{equation}\label{eq:req42}
 \rho(P_T)\le 5-D+d_T.
\end{equation}
If $d_T=D$ it is automatic. If a one-block extension has the same right side, its check implies this one by monotonicity. All other bounds are required explicitly, using $U$ or \eqref{eq:last42}. A successful template therefore proves \eqref{eq:section42} in every characteristic.

\paragraph{How the templates are found.}
The first proposal uses the pair and triple intersections in that order. For each nonempty intersection indexed by $t$, let $H_t$ be the pair bound above or the size for a triple. Add as many relations as needed to bring the count supported within these labels to at least
\[
 H_t+\sum_{i\in t}(5-a_i)-5 .
\]
Each new row uses one coordinate of each indicated label, cycling through that label's coordinates on successive uses. This accounts for the excess of the desired intersection dimension over the one suggested by independent forms. The verifier also contains a short list of alternative rows, encoded by the sums of $2^j$ over their supports, with coordinates numbered from zero. In two successful cases a set of rank at most four containing three or more tests supplies a shared vanishing coordinate, replacing one coordinate of each contained test. The choice of rows and the search order are only ways of proposing witnesses. Every proposal used in the proof passes the same rank and containment checks.

\begin{example}[One of the Ingleton checks]\label{ex:rank42}
Take ranks $(3,3,4,4,4)$ and the six nonempty membership classes
\[
\begin{array}{c|rrrrrr}
 s&03&04&23&24&134&012\\
 |P_s|&2&2&3&2&2&2.
\end{array}
\]
In seven coordinates use row masks $5,26,104$, giving $D=4$. For example the last row is $z_3+z_5+z_6=0$. The common free dimension of Lemma~\ref{lem:section42} is important. The remaining bound after the submodular checks is $\rho(P_{04}\cup P_{23})\le4$. Put $(A,B,C,D')=(P_{134},P_{012},P_{04},P_{23})$. The five positive upper bounds in the order of \eqref{eq:last42} are $(3,3,4,3,4)$. Indeed $AB=E_1$, $BC\subseteq E_0$, $AD'\subseteq E_3$, $BD'\subseteq E_2$. For $AC$ use $(E_0\cup E_1)\cap E_4$, since $E_0\cup E_1$ has rank at most four and is not contained in $E_4$. Also $A,B$ have rank two, $ABC$ has rank at least four, and $ABD'$ spans. For the last assertion $D'$ has rank three by the coloop rule, $A$ lies outside $E_2$, so $AD'$ spans $E_3$, and $B$ lies outside $E_3$. The required bound is $17-2-2-4-5=4$.
\end{example}

The following counts use the first successful check in the specified order. The initial table includes intersections with exact flats. Refinement uses unions of exact flats and the intersection rules. A second union pass uses all available bounds.
\[
\begin{array}{lr}
\toprule
 \text{Disposition}&\text{Tuples}\\
\midrule
 \text{Initial proposal and initial bounds}&3453\\
 \text{Initial proposal after refinement}&9993\\
 \text{Alternative rows}&338\\
 \text{Shared coordinate}&2\\
 \text{Second union pass}&9\\
 \text{Final Ingleton check}&22\\
 \text{Contradiction between upper and lower bounds}&1200\\
\midrule
 \text{Total}&15017\\
\bottomrule
\end{array}
\]
There is no uncovered tuple. Each inconsistent tuple is impossible and all the others give the required dominator by Lemma~\ref{lem:section42}.

\subsection{Rank intervals in the six remaining cases}\label{intervals}
For each union $X$ of whole nonempty membership classes keep integer bounds $l(X),u(X)$ on its rank. In the rank-$R$ orientation initialize by
\[
 \max\{\min(2,|X|),R-|\overline X|+\min(2,|\overline X|)\}
 \le \rho(X)\le\min(R,|X|).
\]
Enter the five exact ranks and independence of each triple intersection on both sides. In primal coordinates independence of the dual set $Z$ says $\rho(\overline Z)=R$. Repeatedly tighten the bounds by isolating each term in the following valid inequalities.
\begin{enumerate}
\item For one more block $P$ disjoint from $X$, use
$0\le\rho(XP)-\rho(X)\le |P|$.
\item Use submodularity for $XP,XQ$ with distinct blocks outside $X$, and for $X,F$ with $F$ any intersection of one to three tests or the complement of a corresponding dual intersection. For example,
$u(X\cup F)\le u(X)+u(F)-l(X\cap F)$
is an update rule, with the old bound retained if stronger.
\item For a flat $F$ obtained by intersecting one to three tests and $X\not\subseteq F$, use
$\rho(X)\ge\rho(X\cap F)+1$.
For $X\subseteq F_{ij}$ containing the nonempty pair block $P=X_{ij}$ use
$\rho(X)\ge\rho(X\setminus P)+|P|$ by the coloop rule. Use both statements also in the dual via $\rho^*(X)=|X|-R+\rho(\overline X)$.
\end{enumerate}
Every update is necessary. The iteration terminates because all intervals are bounded and integral. An empty interval discards the branch. When a construction needs a further choice, branch over every integer in an unresolved interval for a pair intersection or pair union. The dual branch prescribes the corresponding complementary ranks by the dual formula.

\paragraph{Constructing witnesses.}
Use the common section of Lemma~\ref{lem:section42}, with $R$ in place of five in the rank-five checks. Write $a_i$ for the five test ranks in the current orientation, using $b_i$ from the original data in the dual. There are $R-a_i$ formal coordinates for test $i$. Use the cyclic proposal given above with $H_t$ the propagated upper bound on the intersection indexed by $t$. For alternatives allow a nonempty sum of coordinates of a label after its individual coordinates have been used. In a further proposal a pair $ij$ receives at least $R-u(E_i\cup E_j)$ relations. Every proposal is checked from scratch using integer unit pivots, back substitution and verification against the original equations. Its origin plays no role in validity.

Specifically, the rows must be independent and the test coordinate equations must give codimension at least $R-a_i$ in the common kernel of dimension $D$. For every nonempty block collection $T$ the computed vectors give a certified lower bound $d_T$ on the dimension of the sum of its available spaces. The remaining requirement is
\[
 \rho(P_T)\le R-D+d_T .
\]
Full dimension is automatic. A larger collection with the same right side suffices by monotonicity, so only maximal such collections need checking. Use the propagated upper bound, or the Ingleton upper bound \eqref{eq:last42} with $U=u$, $L=l$. The latter formula is valid also with overlapping arguments. Success on the dual side gives the original witness by duality.

\paragraph{An overlapping Ingleton certificate.}
For $(r,k)=(6,6)$ consider $a=(4,4,4,4,5)$, $x=0120210000$, $y=2100010200$ in the pair order described above. Encode a subset of the five labels by a binary mask with label zero in the low bit. The occupied types in order and their multiplicities are
\[
 (5,9,6,10,28,26,21,19),\qquad (1,2,2,1,2,1,1,2).
\]
Now use masks on these eight blocks, starting with the low bit. For example $102=2+4+32+64$ selects blocks two, three, six and seven. With coordinate row masks $261,336$ the remaining requirement is $\rho(102)\le5$. Choose the four arguments of Ingleton to have masks $(128,112,66,36)$. The last two have union $102$, and both meet the second argument. The upper bounds on the five positive sets and the lower bounds on the four other negative sets give
\[
 \rho(102)\le(5+4+4+5+5)-(2+4+6+6)=5.
\]

\paragraph{Completion for twelve and thirteen elements.}
Both cases have rank six in the chosen orientation. The count records the first successful check on each tuple. Branching requires a successful check in every feasible child. The two orientations can use different certificates.
\[
\begin{array}{lrr}
\toprule
 \text{Disposition}&n=12& n=13\\
\midrule
 \text{Inconsistent intervals}&13{,}533&88{,}064\\
 \text{Initial primal construction}&6{,}864&53{,}689\\
 \text{Initial dual construction}&140&345\\
 \text{Ingleton completion}&8&7\\
 \text{Alternative rows}&6&14\\
 \text{Branching on ranks}&5&106\\
 \text{Additional templates}&0&7\\
\midrule
 \text{Total}&20{,}556&142{,}232\\
\bottomrule
\end{array}
\]
Here and below the row lists are proposals only. The verifier recomputes the containments and dimension bounds, including for every additional template.

\subsection{Preliminary checks for fourteen and fifteen elements}
For one to three labels $t$ write $D_t=\bigcap_{i\in t}E_i$, $B_t=\bigcup_{i\in t}E_i$. Use upper bounds $h_t$ for $\rho(D_t)$ given by the exact ranks on single tests and triple intersections and by $\min(f_{ij},u_{ij})$ in \eqref{eq:pair41} on pairs. Whenever
\[
      h_t+\sum_{i\in t}c_i\le r\qquad(D_t\ne\varnothing)
\]
holds for all these $t$, the identity in Theorem~\ref{thm:quot83} succeeds. Indeed the intersection of the formal block sums for $T$ is the direct sum on the labels common to all its types. With no common labels the required bound is automatic, and otherwise $P_T$ lies in the corresponding $D_t$.

Use lower bounds $d_t$ given by the same exact ranks on singletons and triples. On a pair $ij$, put $Y=F_{ij}\setminus X_{ij}$ and use
\[
 d_{ij}=x_{ij}+
 \max\Big\{\min(2,|Y|),\
     \max_{h\notin\{i,j\}}\big(|D_{\{i,j,h\}}|
                 +\mathbf1_{D_{\{i,j,h\}}\ne Y}\big)\Big\}.
\]
This uses the coloop rule, simplicity and flatness of every triple intersection. Use zero on empty intersections. For a set $X$ take a lower bound $L(X)$ as the maximum of $\min(2,|X|)$ and the applicable expressions
\[
 \begin{array}{ll}
 d_t+\mathbf1_{X\ne D_t} &\text{if }\varnothing\ne D_t\subseteq X,\\
 r-m_{ij}+l^*_{ij}-|B_{ij}\setminus X|
            &\text{if }X\subseteq B_{ij}\text{ and }D_{ij}\ne\varnothing .
 \end{array}
\]
The first uses flatness and the second uses the dual lower bound in \eqref{eq:pair41}. Compare $d_t,L(D_t)$ with $h_t$. For nonempty $D_t,D_v$ with $D_t\not\subseteq D_v$ and $|t\cup v|\le3$ also check
\[
 d_{t\cup v}+1\le h_t,\qquad
 d_{t\cup v}+L(D_t\cup D_v)\le h_t+h_v
\]
by flatness and submodularity. These tests can be applied in both orientations. The counts below are numbers of incidence tuples at fourteen points.

\[
\begin{array}{lrr}
\toprule
 & (6,8)&(7,7)\\
\midrule
\text{Generated}&436{,}915&1{,}838{,}939\\
\text{After dual ordering}&436{,}915&1{,}030{,}344\\
\text{After the two identity tests alone}&227{,}306&486{,}528\\
\text{Still requiring rank intervals}&74{,}188&160{,}105\\
\bottomrule
\end{array}
\]

For example, in the rank-seven case take
\[
 a=44555,\quad x=0022100220,\quad y=0300000002,\quad b=55555,
\]
where strings list the entries in the order used for the incidence tuples. On the dual side the occupied type masks and sizes are
\[
 (5,24,22,14,25,19,11),\qquad(3,2,2,2,1,2,2).
\]
Each label has two formal coordinates. Quotient by the span of the four vectors with support masks $276,104,525,142$. The sole further bound is $\rho^*(P_{19})\le5$, where the subscript now denotes a mask on the seven occupied types. The propagated upper bound is six. Ingleton with masks $(104,4,18,1)$ gives the required improvement
\[
 \rho^*(P_{19})\le(5+6+6+4+4)-(4+2+7+7)=5 .
\]
In this example each of the four relations uses three labels. For instance the vector with mask $525$ uses both coordinates of its second label and one coordinate from each of its first and fifth labels.

The two residual populations in the last row are checked by the interval and integer procedures in Section~\ref{intervals}.

\subsection{Disjoint relations at fifteen elements}
Before computing full intervals, apply the partition criterion from Theorem~\ref{thm:parts84}. The ranks differ from their coranks, so no extra dual ordering is imposed.
\[
\begin{array}{lrr}
\toprule
 &(6,9)&(7,8)\\
\midrule
\text{Generated}&927{,}043&8{,}618{,}487\\
\text{After the two identity tests}&553{,}355&4{,}502{,}284\\
\text{After the preliminary rank tests}&167{,}837&1{,}510{,}861\\
\text{After disjoint relation checks}&5{,}697&79{,}543\\
\bottomrule
\end{array}
\]
These numbers count tuples of ranks and incidence multiplicities.
The first two reductions are exactly the identity and small-set checks
of the preceding subsection.

Here are the details of the additional reduction. Store intervals $[l(X),u(X)]$
on nonempty intersections $D_t$ of at most three tests and unions $B_{ij}$.
Use the previous bounds, including $\rho(B_{ij})\le a_i+a_j-l(D_{ij})$,
where an empty intersection has rank zero. For any set $Y$ start with the
size, rank, simplicity and cosimplicity bounds. Each stored $X$ gives
\[
 l(X)-|X\setminus Y|+\epsilon_X(Y)\le\rho(Y)\le u(X)+|Y\setminus X|.
\]
One may use $\epsilon=0$ throughout or take the following improvements.
For a flat $D_t$ use $\mathbf1_{Y\setminus X\ne\varnothing}$ by adjoining
$Y$ to $X$. For a union $B_{ij}$ use
$\mathbf1_{X\setminus Y\ne\varnothing}$, since $B_{ij}$ is cyclic and
removing its first element costs no rank. Here cyclicity follows since
both tests are cyclic. Write $L$ for the maximum of the lower bounds.
For stored $X,X'$ use
\[
 L(X\cap X')+L(X\cup X')\le \rho(X)+\rho(X')\le u(X)+u(X').
\]
This detects contradictions, improves either lower bound, or gives
an upper bound on the intersection or union by subtracting the lower
bound on the other. Extend any such upper bound to $Y$ by charging one
per point outside the bounded set.

Try pair relations first and then triples. At $t$ use
\[
 \max\{0,u(D_t)+\textstyle\sum_{i\in t}c_i-r
                 -\#\{A\in\mathcal A:A\subseteq t\}\}
\]
new relations for a nonempty $D_t$. If the coordinate capacities allow,
apply Theorem~\ref{thm:parts84} using the partition requests above.
One may branch over possible pair intersection ranks, updating the
bounds on pair unions by submodularity. Failure of a proposal only sends
the tuple to the next check. The remaining cases use the rank intervals,
unit pivots, and Ingleton certificates of Section~\ref{intervals}.
For four tuples the verifier also allows a split on the rank of
one further union of occupied types. For example, take
\[
  a=45556,\quad x=3000110022,\quad y=0002220000,\quad b=56666.
\]
In the order used for the masks, the data are
\[
\begin{array}{c|rrrrrrrr}
\text{Type}&3&6&10&20&24&14&25&21\\
\text{Multiplicity}&3&1&1&2&2&2&2&2
\end{array}
\]
Here $(r,k)=(7,8)$. Mask $230=2+4+32+64+128$ selects eight points in five blocks. Its rank interval is $[5,6]$. The two certificates are
\[
\begin{array}{ccl}
\toprule
\rho(P_{230}) & \text{Orientation} &\text{Row masks}\\\midrule
 6 &\text{Primal}&9,\ 546,\ 644,\ 336\\
 5 &\text{Dual}&513,\ 42,\ 148,\ 1344\\
\bottomrule
\end{array}
\]
In the dual, the block labels are $(17,6,10,28,25,21,11,7)$ in program order. The complement is mask $200=8+64+128$, with dual rank $5+8-8=5$ in the second branch. Thus the two branches can use different orientations. No single proposal has to work for both.

\subsection{Completeness and reproduction}
The following table accounts for every tuple sent to the final interval calculation at sizes fourteen and fifteen. The entry \emph{Other rows} combines the extra and alternate proposals. A branch is counted once at its root. Contradiction counts here exclude tuples removed in the preliminary passes.
\[
\begin{array}{lrrrr}
\toprule
 (r,k)&(6,8)&(7,7)&(6,9)&(7,8)\\\midrule
 \text{Inconsistent}&22{,}948&61{,}979&936&25{,}290\\
 \text{Primal}&50{,}154&89{,}938&4{,}258&39{,}408\\
 \text{Dual}&367&4{,}033&276&8{,}101\\
 \text{Other rows}&79&206&163&1{,}798\\
 \text{Ingleton completion}&11&22&19&61\\
 \text{Branched}&629&3{,}927&45&4{,}885\\\midrule
 \text{Total}&74{,}188&160{,}105&5{,}697&79{,}543\\
\bottomrule
\end{array}
\]
No branch is left unresolved. The dual construction transfers to the primal by complementary ranks. Every integer dimension certificate works over every field, and the common section needs only infinitude. This excludes the chosen minimal failure and completes the proof of Theorem~\ref{positive}(b).\hfill$\square$

\paragraph{Reproducing the checks.}
The full verifier is stored as plain text after the end of the \LaTeX{} document. With the source named \texttt{paper.tex}, run
\begin{verbatim}
sed -n 's/^%Q13 //p' paper.tex > verify.py
python3 verify.py quick
WORKERS=4 python3 verify.py all
\end{verbatim}
Use Python 3.10 or later with assertions enabled. The quick check verifies the source digests and the small counting arguments, including all 100 down-sets and 274 drops in a redundant check of Lemma~\ref{lem:split41} allowing every occurrence pattern. It also reconstructs the four worked examples using a separate Python implementation of rank intervals and integer elimination. It checks every nonempty block family, including both branches of the last example, for a total of $63+255+127+2\cdot255=955$ checks. This second implementation tests the examples only. It does not replace the four exhaustive stages. Run them separately by replacing \texttt{all} with \texttt{5}, \texttt{13}, \texttt{14} or \texttt{15}. Stage \texttt{5} uses the standard library alone. Stage \texttt{13} covers both twelve and thirteen points. The last three stages use GNU C++17 on Linux with the fork start method. The wrapper checks the embedded stage files, writes them to temporary directories and stops on a failed check. No external database is used.

\Needspace{9\baselineskip}
\section{Scope of the reduction}
The smallest size left open by these results is sixteen, with rank and corank $(6,10)$, $(7,9)$ or $(8,8)$ up to duality. For any minimal failure, in both orientations a failing list reduced to cyclic flats must have at least three tests of codimension at least two, with no tested flat containing any of these three at a rank difference of one as in Corollary~\ref{cor:promote84}. The finite list in Theorem~\ref{thm:finite41} applies beyond these ranges. Its size bound gives no practical enumeration of the entire list. In particular the calculations in Section~\ref{check} do not decide unrestricted sufficiency, even in characteristic zero.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.



\begin{thebibliography}{10}
\small\setlength{\itemsep}{2pt}
\bibitem{four} Y. Li, Foundations of quantitative transfer theory: obstruction depth, covering width, and sharp rank interpolation, preprint (2026), \href{https://hexagonmath.org/2612.09352v1}{Hexagon 2612.09352v1}.
\bibitem{ing} A. W. Ingleton, Representation of matroids, in D. J. A. Welsh (ed.), \emph{Combinatorial Mathematics and its Applications}, Academic Press, London, 1971, 149--167.
\bibitem{five} Y. Li, Five positive terms in information inequalities: a sharp threshold and a four-variable reduction, preprint (2026), \href{https://hexagonmath.org/2612.10137v1}{Hexagon 2612.10137v1}.
\bibitem{gcg42} L. Guill\'e, T. H. Chan and A. Grant, The minimal set of Ingleton inequalities, preprint (2008), \href{https://arxiv.org/abs/0802.2574}{arXiv:0802.2574}.
\bibitem{natural36} J. E. Bonin, C. Chun and T. Fife, The natural matroid of an integer polymatroid, \emph{SIAM J. Discrete Math.} 37 (2023), 1751--1770, \href{https://doi.org/10.1137/22M1521122}{doi:10.1137/22M1521122}.
\bibitem{nelson} P. Nelson and J. van der Pol, Doubly exponentially many Ingleton matroids, \emph{SIAM J. Discrete Math.} 32 (2018), 1145--1153, \href{https://doi.org/10.1137/17M1160094}{doi:10.1137/17M1160094}.
\bibitem{rado} R. Rado, A theorem on independence relations, \emph{Quarterly Journal of Mathematics, Oxford Series} 13 (1942), 83--89, \href{https://doi.org/10.1093/qmath/os-13.1.83}{doi:10.1093/qmath/os-13.1.83}.
\bibitem{sturm41} T. Sturm, \emph{Algorithmic Quantifier Elimination}, lecture notes, 14 July 2023, Section 9.2, \href{https://www.mpi-inf.mpg.de/fileadmin/inf/rg1/Documents/2023-07-14-lnqe.pdf}{Max Planck Institute for Informatics}.
\bibitem{dfz} R. Dougherty, C. Freiling and K. Zeger, Linear rank inequalities on five or more variables, preprint (2009, revised 2010), \href{https://arxiv.org/abs/0910.0284}{arXiv:0910.0284}.
\bibitem{tight} F. Mat\'u\v{s} and L. Csirmaz, Entropy region and convolution, preprint (2013), \href{https://arxiv.org/abs/1310.5957}{arXiv:1310.5957}, Section~3.
\end{thebibliography}
\end{document}